\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,needspace,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{{\mathbb R}}

\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\numberwithin{equation}{section}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\calE}{\mathcal E}
\newcommand{\calJ}{\mathcal J}
\newcommand{\calD}{\mathcal D}

\newcommand{\bbE}{\mathbb E}
\newcommand{\Id}{\mathsf{Id}}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\Cov}{Cov}
\hypersetup{pdftitle={The sharp position and momentum uncertainty relation at fixed entropy},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
The sharp position and momentum uncertainty relation at fixed entropy\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.0, 27 December 2026
\end{center}

\noindent\textbf{Abstract.}
We determine the least sum of position and momentum entropies at prescribed von Neumann entropy in every dimension.
With $[Q_j,P_k]=i\delta_{jk}$, a state of entropy $d g(n)$ satisfies
\[
                 h(Q)+h(P)\ge d\log\big(2\pi e(n+1/2)\big),
 \qquad g(n)=(n+1)\log(n+1)-n\log n .
\]
The minimizers are products of thermal states of equal temperature, up to displacements and real invertible changes of coordinates.
No moment assumption is needed.
The curve contains the sharp pure-state bound and gives the exact correction to the Frank--Lieb inequality at every finite entropy.
For families of Gaussian measurements, suppose the detectors from which some noise can be removed together see every phase-space direction. We prove that strict subspace inequalities characterize attainment. In the attained case every minimizing sequence converges in trace norm up to displacement to a single Gaussian state. The minimum is real analytic in the prescribed entropy with strictly positive second derivative at positive entropy. Removing noise while adjusting the weights preserves the stationary equation and makes equality rigid.
We also obtain sharp trace bounds and classify the maximizers of relative entropy contraction for a random position or momentum measurement. A single shared choice between two product measurements obeys a maximum rule.

\section{The minimum at prescribed entropy}\label{s:main}
A pure Gaussian wave function minimizes the sum of the position and momentum entropies. At high temperature a very mixed oscillator state approaches a different sharp bound, one that includes the entropy of the state itself.
We determine the minimum between these two regimes.

Let $\rho$ be a positive operator of trace one on $L^2(\R^d)$, $d\ge1$.
Write $Q_j=x_j$ and $P_j=-i\partial_{x_j}$.
We use the Fourier transform
\[
          \widehat u(p)=(2\pi)^{-d/2}\int e^{-i p\cdot x}u(x)\dd x .
\]
For a spectral decomposition $\rho=\sum_j r_j|u_j\rangle\langle u_j|$,
the laws of $Q$ and $P$ have densities
$f=\sum_j r_j|u_j|^2$ and $k=\sum_j r_j|\widehat u_j|^2$.
All logarithms are natural. Write $h(f)=-\int f\log f$, $h_\rho(Q)=h(f)$,
$h_\rho(P)=h(k)$ and $S(\rho)=-\Tr\rho\log\rho$, with $0\log0=0$.

For $n\ge0$ let $\tau_n$ be the one-mode thermal state with mean occupation $n$.
Its probabilities in the Hermite basis, beginning at $j=0$, are
\[
             \frac1{n+1}\left(\frac n{n+1}\right)^j .
\]
At $n=0$ this denotes the vacuum. Both measured laws are centered Gaussian with variance $n+1/2$, and $S(\tau_n)=g(n)$. These assertions follow by summing the geometric series for the entropy and using Mehler's formula for the density.
An invertible real matrix $L$ acts on states by the unitary $u(x)\mapsto |\det L|^{-1/2}u(L^{-1}x)$.
This changes the two random vectors by $L$ and $L^{-T}$, respectively. A displacement translates the position and modulates by a character.

\begin{theorem}\label{t:sharp}
Suppose the position and momentum densities satisfy
\begin{equation}\label{e:hyp}
     \int f\log_+(1/f)+\int k\log_+(1/k)<\infty .
\end{equation}
Then both differential entropies and $S(\rho)$ are finite. For the unique $n\ge0$ such that $g(n)=S(\rho)/d$,
\begin{equation}\label{e:sharp}
       h_\rho(Q)+h_\rho(P)\ \ge\ d\log\big(2\pi e(n+1/2)\big).
\end{equation}
Equality holds precisely for displacements and real invertible changes of coordinates of $\tau_n^{\otimes d}$.
\end{theorem}

The endpoint $n=0$ gives $d\log(\pi e)$, the bound of Bia{\l}ynicki-Birula and Mycielski~\cite{BBM} and Beckner~\cite{Beckner}.
For states with finite measured entropies Frank and Lieb~\cite[Theorem~2.1]{FL} proved that
\begin{equation}\label{e:FL}
 h_\rho(Q)+h_\rho(P)\ge d\log(2\pi)+S(\rho) .
\end{equation}
Their constant is sharp in the high-temperature limit. Floerchinger, Haas and M\"uller-Groeling~\cite{FHM} compare the two bounds on the thermal family. The missing step is to optimize over all states of the same entropy.
Already at one mode and $n=1$, the difference between the right sides of \eqref{e:sharp} and \eqref{e:FL} is $1+\log(3/2)-2\log2$.
For general $s=S(\rho)/d$ the optimal improvement per mode is
\begin{equation}\label{e:improve}
     1+\log\big(g^{-1}(s)+1/2\big)-s
               =\frac{e^2}{24}e^{-2s}+O(e^{-4s})\qquad(s\longrightarrow\infty).
\end{equation}
Indeed $g(n)=1+\log v-1/(24v^2)+O(v^{-4})$ at $v=n+1/2$.
The difference is positive and strictly decreasing, since
$\log((v+1/2)/(v-1/2))>1/v$.
For $s>0$ the new bound also strictly exceeds the pure-state bound.

The two older bounds optimize different functionals. To recover the whole curve we minimize
\begin{equation}\label{e:objective}
   \calJ_\lambda(\rho)=h_\rho(Q)+h_\rho(P)-\lambda S(\rho),
                         \qquad 0\le\lambda<1 .
\end{equation}
The common temperature of the modes in Theorem~\ref{t:sharp} will follow from the uniqueness of the minimizing occupation for each slope.
In the language of quantum Brascamp--Lieb inequalities~\cite{BST,DPT}, \eqref{e:FL} is at the dimension balance for the two measurements.
At $0<\lambda<1$, dividing by $\lambda$ gives a weighted sum of output dimensions of $2d/\lambda$ in place of $2d$.
The entropy problem also differs from minimizing a weighted sum of several quadrature entropies without an entropy constraint~\cite{Lian,Hu}.

A difficulty with the two-copy method for Gaussian optimization~\cite{GN} is that the copies become correlated after a rotation.
Discarding those correlations can change the objective in either direction.
We measure the position of the first output and the momentum of the second.
These measurements commute. The exact remainder after conditioning consists of two mutual informations, both with nonnegative coefficients.
An arbitrarily small energy penalty is useful twice. It ensures existence and forces the conditional means to vanish, even though the conditional states could have depended on the outcomes.
This last property identifies the Gaussian laws without a limit theorem.

The same minimum determines the cost of measurement noise.
For example let $Z_1,Z_2$ be independent standard Gaussian vectors independent of the respective inputs.
For $\sigma_Q,\sigma_P>0$ and fixed $S(\rho)=d g(n)$ one has
\begin{equation}\label{e:noisy}
 \begin{split}
 h(Q+\sigma_Q Z_1)+h(P+\sigma_P Z_2)
       &\ge d\log\big(2\pi e(v+\sigma_Q\sigma_P)\big),\\
 v&=n+1/2 .
 \end{split}
\end{equation}
Here we take states satisfying \eqref{e:hyp}. Indeed, put $N(X)=e^{2h(X)/d}/(2\pi e)$.
The entropy power inequality~\cite{Stam} bounds the product of the noisy entropy powers below by
\[
    (N(Q)+\sigma_Q^2)(N(P)+\sigma_P^2)
        \ge \left(\sqrt{N(Q)N(P)}+\sigma_Q\sigma_P\right)^2 .
\]
Here the entropy power inequality also applies without a second moment. For a finite-entropy input $X$, condition on $|X|\le R$ and use the finite-variance inequality there. The entropy of this conditional input converges to $h(X)$ by absolute integrability. For the omitted part the noisy entropy is bounded below by the entropy of the added Gaussian, by concavity. Concavity for the two-part mixture and passage to the limit give the asserted bound, allowing infinite noisy entropy.

By \eqref{e:sharp} this proves \eqref{e:noisy}. It is attained by dilating the thermal product to position covariance $v(\sigma_Q/\sigma_P)\Id$. Thus the geometric mean of the two noise variances is exactly the increase of $v$ in the optimum.

Noise also changes the question of attainment. Consider one mode, and add the entropy of an exact position measurement with weight $u$ to the sum of the two unit-noise entropies. Squeezing the position variance to zero decreases the exact entropy while the noisy position entropy remains bounded below. At $u=1$ the divergent terms cancel, leaving a finite limit. It takes an equality argument to decide whether a state of finite squeezing might do just as well.

In the general problem the Gaussian value and the rank test for finiteness are available from~\cite[Theorems~8.2 and~9.1]{Nie}. Theorem~\ref{t:rank} below gives an exact test for attainment when the detectors with removable Gaussian noise span phase space. It settles the borderline example above by excluding every minimizer. In the attained case we prove a positive Hessian bound and recover the multiplicity of the lowest oscillator frequency from the low-entropy slope. Theorem~\ref{t:stability} shows that even sequences with unbounded energy approach the unique minimizing state in trace norm after displacements. Its proof uses a binary measurement record detecting mass that would escape to infinity.

The proof of the position and momentum inequality occupies Sections~\ref{s:split}--\ref{s:tail}.
Section~\ref{s:rigid} identifies all equality cases, including those for which moments are initially unavailable.
Section~\ref{s:dual} gives the trace and contraction inequalities. Section~\ref{s:pair} proves the general rule for one shared choice. Sections~\ref{s:balance}--\ref{s:applications} treat Gaussian measurements, including singular noise and the equality cases for the contraction in Section~\ref{s:dual}.

\section{An exact identity for two blocks}\label{s:split}

Write $\calE(\rho)=\Tr\rho(|Q|^2+|P|^2)$, interpreted as a quadratic form. We begin with finite energy. We record the compactness facts that will be used both for existence and to pass to the limit in conditional states.

\begin{lemma}\label{l:compact}
In a fixed number of modes the set of states with $\calE\le M$ is compact in trace norm. On this set $h(Q)$, $h(P)$ and $S$ are finite and continuous.
For arbitrary finite energy the absolute entropy integrals and $S$ are bounded by $C_d(1+\calE)$.
\end{lemma}

\begin{proof}
The oscillator has finite-dimensional spectral subspaces below any finite level $R$ and the probability $b$ above that level is at most $M/R$. The low-energy compression approximates the state in trace norm with error at most $2\sqrt b+b$ by the Hilbert--Schmidt Cauchy--Schwarz inequality on the off-diagonal blocks. Lower semicontinuity of energy proves compactness.

The Gibbs bound, obtained by comparison with a product of thermal states, gives $S\le d g(\calE/(2d)-1/2)$ for finite energy.
Pinching at level $R$ changes entropy by at most the binary entropy of $b$. Indeed the pinching is an average of two unitary conjugations and can also be realized by recording the block in a two-dimensional system and discarding the record. Subadditivity bounds the increase by the entropy of the record.
The contribution of the normalized upper block to the average entropy is at most $bd\,g(M/(2db)-1/2)$, interpreted as zero for $b=0$.
These errors tend to zero uniformly. Finite-dimensional continuity on the lower block proves continuity of $S$.

For the position density write $f=\|u\|^2$ where $u(x)=(\sqrt{r_j}u_j(x))_j$ takes values in a Hilbert space. The scalar function $\sqrt f$ has gradient norm in $L^2$ bounded by $\|\nabla u\|_2\le\sqrt{\calE}$. Sobolev embedding gives an $L^{1+a}$ bound on $f$ for some $a>0$ depending only on $d$, with
$\int f^{1+a}\le C_d(1+\calE)^{1+a}$.
The integral of $f\log_+ f$ is at most $a^{-1}\log(1+\int f^{1+a})$ by Jensen. Its integrand is uniformly integrable at bounded energy and its integral outside large balls tends uniformly to zero by interpolation between $L^1$ and $L^{1+a}$. For the other part use
\[
             f(x)\log_+(1/f(x))\le |x|f(x)+e^{-|x|-1}.
\]
The bound on the second moment controls the tails here as well. The measured densities converge in $L^1$ under trace-norm convergence, as follows by testing on bounded multiplication operators. This proves the assertions for position. Fourier transformation interchanges the two estimates.
\end{proof}

For two blocks $A,B$ with $a,b$ modes, purify their joint state on a further system $E$. In the mixed representation with coordinates
\[
                     C=Q_A,\qquad D=P_B
\]
the purification is a vector $u(c,z)$ with values in the Hilbert space of $E$. The joint density is $\|u(c,z)\|^2$. At outcome $D=z$, normalize the slice $u(\cdot,z)$ and trace out $E$ to obtain the state $\rho_{A|z}$ on $A$. Define $\rho_{B|c}$ in the same manner. Conditional states are only required almost everywhere under their outcome laws. Integrals of conditional functionals below include these laws.

\begin{proposition}\label{p:identity}
For a finite-energy joint state and any $0\le\lambda\le2$ one has
\begin{align}
 \calJ_\lambda(\rho_{AB})
  ={}&\bbE_D\calJ_\lambda(\rho_{A|D})
       +\bbE_C\calJ_\lambda(\rho_{B|C}) \notag\\
    &+(2-\lambda) I(C:D)+\lambda I(C:D\mid E).
       \label{e:identity}
\end{align}
Both information terms are nonnegative. The identity also holds with $\calJ_\lambda$ replaced throughout by $\calJ_\lambda+\eps\calE$, for any $\eps\ge0$.
\end{proposition}

\begin{proof}
Each block energy is the average of the corresponding conditional energies, by taking partial traces and then increasing bounded truncations. Lemma~\ref{l:compact} justifies averaging the entropies.
All joint classical entropies used here, including $h(C,D)$, are finite by the lemma applied after the appropriate partial Fourier transforms.

Measuring $Q_B$ after $C$ and $P_A$ after $D$ gives the ordinary conditional laws of the two like measurements. Measuring $Q_A$ after $D$ and $P_B$ after $C$ gives the two conditional laws of the mixed measurement. Thus the sum of the four averaged differential entropies is
\[
  h(C\mid D)+h(P_A\mid D)+h(Q_B\mid C)+h(D\mid C)
    = h(Q_A,Q_B)+h(P_A,P_B)-2 I(C:D).
\]
For a classical record $Z$ put $S(E|Z)=\int S(\rho_{E|z})\dd\Pr_Z(z)$. The slice construction gives
\[
 \begin{split}
 S(E)&=S(AB),\qquad S(E|C,D)=0,\\
 S(E|D)&=\bbE_D S(\rho_{A|D}),\qquad
 S(E|C)=\bbE_C S(\rho_{B|C}).
 \end{split}
\]
Insert these equalities into
\begin{equation}\label{e:hybrid}
 I(C:D\mid E)=I(C:D)+S(E|C)+S(E|D)-S(E)-S(E|C,D)
\end{equation}
to obtain \eqref{e:identity}.

For completeness, \eqref{e:hybrid} is nonnegative by strong subadditivity~\cite{LR} on finite partitions of the records, followed by refinement. To justify refinement, take nested finite partitions generating the Borel sets on each factor. Classical mutual information converges by the partition formula for relative entropy. For any of the three records the cell averages of $\rho_{E|z}$ converge in trace norm almost everywhere to the conditional state. This follows by conditional expectation, first for simple trace-class valued functions and then by $L^1$ approximation and the scalar maximal inequality for their norm differences. The average entropy of the cell states dominates $S(E|Z)$ by concavity. For the reverse bound use
\[
       S(E)-S(E|Z)=
          \int \calD(\rho_{E|z}\,\|\,\rho_E)\dd\Pr_Z(z).
\]
Here $\calD(\eta\|\omega)=\Tr\eta(\log\eta-\log\omega)$ denotes quantum relative entropy with the usual support convention, and we use the same notation for classical relative entropy. This formula follows by integrating the cross entropy, which is finite since $S(E)<\infty$. Lower semicontinuity of relative entropy and Fatou's lemma give the required upper limit for the average cell entropy. The finite-partition identities therefore pass to the limit.
\end{proof}

For the cost with a fixed $\lambda\in[0,1)$ and $\eps\ge0$, let $m_d(\lambda,\eps)$ denote its infimum over finite-energy $d$-mode states.
It is finite by \eqref{e:FL} and the vacuum test. Proposition~\ref{p:identity} and product states give
\begin{equation}\label{e:tensor}
       m_{a+b}(\lambda,\eps)=m_a(\lambda,\eps)+m_b(\lambda,\eps).
\end{equation}
If a state attains this infimum, $C$ and $D$ are independent and almost every conditional state attains the infimum in its own block. The same statement holds with the roles of position and momentum interchanged. For a minimizing sequence the mutual information and the two mean excess costs all tend to zero.

\section{Gaussian laws from conditional means}\label{s:means}

\begin{proposition}\label{p:pen}
For $0\le\lambda<1$ and $\eps\ge0$,
\begin{equation}\label{e:pen}
 m_d(\lambda,\eps)
   =d\min_{n\ge0}
       \left\{\log\big(2\pi e(n+1/2)\big)-\lambda g(n)
                        +2\eps(n+1/2)\right\}.
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{e:tensor} it suffices to consider one mode. Take $\eps>0$.
By \eqref{e:FL}, every minimizing sequence has bounded energy. By Lemma~\ref{l:compact} and lower semicontinuity of energy there is a minimizer $\rho$.
Every minimizer is centered. Indeed a displacement preserves $\calJ_\lambda$ and removes the energy of the two means.

Rotate the coordinates of $\rho\otimes\rho$ through an arbitrary angle $\theta$. With $c=\cos\theta$ and $s=\sin\theta$, the new momenta are
\[
                   U=cP_1+sP_2,\qquad Y=-sP_1+cP_2
\]
and the positions undergo the same transformation. Orthogonality preserves energy and each joint differential entropy, and the change is unitary. The output is therefore a minimizer by \eqref{e:tensor}.
Conditioning the first output on the second momentum gives a one-mode minimizer. Centering implies the classical identity
\begin{equation}\label{e:regress}
                        \bbE[U\mid Y]=0 .
\end{equation}
The second moment is available for the minimization, but only a first moment is needed in the following calculation. For every real $t$,
\[
              \frac{\mathrm d}{\mathrm d\theta}\bbE e^{itY}
                  =-it\,\bbE[Ue^{itY}]=0 .
\]
Here $P_1,P_2$ are independent with the same law. Their common characteristic function $\phi$ therefore satisfies
\[
          \phi(x)\phi(y)=\phi(\sqrt{x^2+y^2}),\qquad x,y\in\R .
\]
Taking $y=0$ gives evenness, hence reality. The identity $\phi(t)=\phi(t/\sqrt2)^2$ and continuity at zero imply strict positivity. Thus $-\log\phi(\sqrt u)$ is continuous and additive on $u\ge0$, and so is a nonnegative multiple of $u$. This proves Gaussianity using only the first moment in the regression argument.
Interchanging the two measurements gives the Gaussian position law as well.

Write the two variances as $a,b$. Dilation preserves the entropy sum and $S$ and replaces $a+b$ by $2\sqrt{ab}$ at the best scale. Since $\eps>0$, both variances must equal some $v$.
The oscillator ground energy gives $v\ge1/2$. Among states of energy $2v$, $\tau_{v-1/2}$ maximizes the entropy by the Gibbs inequality, with the ground state covering $v=1/2$.
Its two differential entropies are those of the minimizer.
This proves \eqref{e:pen} for positive $\eps$.
For $\eps\downarrow0$ the left side tends to $m_d(\lambda,0)$ by testing any fixed finite-energy state. The same argument applies to the right side. The expression for $\eps=0$ tends to infinity with $n$ because $\lambda<1$.
\end{proof}

Let
\[
       a(n)=\log\big(2\pi e(n+1/2)\big),\qquad
       \lambda(n)=\frac{1}{(n+1/2)\log(1+1/n)}
                     \quad(n>0),\qquad \lambda(0)=0 .
\]
The function $\lambda(n)$ increases strictly from zero to one. Indeed its reciprocal equals $\operatorname{artanh}(u)/u$ for $u=(2n+1)^{-1}$.
Since $a'(n)/g'(n)=\lambda(n)$, the function $a\circ g^{-1}$ is strictly convex with these slopes.
In particular the unpenalized minimum at $\lambda=\lambda(n)$ is
\begin{equation}\label{e:support}
   m_d(\lambda,0)=d\,[a(n)-\lambda g(n)].
\end{equation}
Taking $d g(n)=S(\rho)$ proves \eqref{e:sharp} at finite energy.
Conversely a minimizer of $\calJ_{\lambda(n)}$ has entropy $d g(n)$ and attains \eqref{e:sharp}. This follows from strict convexity, also for the horizontal supporting line at $n=0$.

\section{Removal of the energy bound}\label{s:tail}

Convolving a probability density with a Gaussian can give infinite entropy if no moment is assumed. Instead we smooth a purification, where one can exploit convexity at small amplitudes.

\begin{lemma}\label{l:regular}
Under \eqref{e:hyp} there are finite-energy states $\rho_j$ converging in trace norm to $\rho$ such that
\[
       h_{\rho_j}(Q)\longrightarrow h_\rho(Q),\qquad
       h_{\rho_j}(P)\longrightarrow h_\rho(P).
\]
Both limits and $S(\rho)$ are finite. The inequalities
$\calJ_\lambda(\rho)\ge m_d(\lambda,0)$ hold for every $0\le\lambda<1$.
\end{lemma}

\begin{proof}
Represent the state by the vector-valued amplitude $u$ of Lemma~\ref{l:compact}. Let $G_r$ be the probability density of the centered Gaussian of covariance $r\Id$ and $b_r(x)=\exp(-r|x|^2/2)$.
Use the normalized amplitudes associated with
\[
          u_r=b_r(G_r*u),\qquad
          \widehat u_r=G_r*(b_r\widehat u).
\]
They have finite energy and converge in $L^2$ to $u$ as $r\downarrow0$.
In particular their reduced states converge in trace norm.

The function
$\Phi(w)=w^2(3+\log_+(1/w))$, with $\Phi(0)=0$, is increasing and convex on $[0,\infty)$. This follows by differentiation on either side of one and the upward jump of the derivative there.
For small $r$, normalization costs at most a factor two on amplitudes and $\Phi(2w)\le4\Phi(w)$. Thus
\[
   \Phi(\|u_r(x)\|/\|u_r\|_2)
               \le 4(G_r*\Phi(\|u\|))(x).
\]
There is the identical estimate on the Fourier side. The majorants converge in $L^1$ by \eqref{e:hyp}. Hence the positive parts of both entropy integrals converge, by convergence in measure and uniform integrability including the tails.

For every approximant the sum of the two negative parts, taken in absolute value, is bounded by the sum of the positive parts minus $m_d(0,0)$. Fatou's lemma on an almost everywhere convergent subsequence makes both negative parts finite for $\rho$.
Now repeat the convex estimate with $\Phi(w)=w^2(3+|\log w|)$. It is again increasing and convex, and $\Phi(2w)\le C\Phi(w)$. This proves convergence of the full entropies.
For any $0<\lambda<1$ the inequality for the approximants bounds their von Neumann entropies uniformly. Lower semicontinuity proves the remaining assertions. At $\lambda=0$ convergence of the two measured entropies suffices.
\end{proof}

The supporting lines give Theorem~\ref{t:sharp} apart from necessity in the equality statement.
We will use the following consequence. If $\rho$ attains equality and $S(\rho)=d g(n)$, its approximants in Lemma~\ref{l:regular} form a minimizing sequence at $\lambda(n)$, since the upper limit of their costs is at most the cost of $\rho$.

\section{Rigidity without moment assumptions}\label{s:rigid}

The centering argument used a positive penalty. When it vanishes, translating a conditional state leaves its cost unchanged. We use two independent thermal partners to recover the distributions instead. After the first conditioning one of the two laws is a Gaussian tilt of the original law. The second conditioning regularizes the other law. The equality statement for the cost will force the covariance of the tilt to be independent of its center.

Fix $n\ge0$, $\lambda=\lambda(n)$ and let $\rho$ be an equality state in dimension $d$.
The following facts also apply to any trace-norm limit of finite-energy minimizing sequences for $\calJ_\lambda$ in this dimension.
Mix the state with an independent $d$-mode thermal minimizer, allowing any real linear change of its coordinates. Write $c,s>0$, $c^2+s^2=1$, for the parameters of the rotation in the two blocks.
In the momentum representation put
\begin{equation}\label{e:rotate}
                  U=cP+sG,\qquad Y=-sP+cG ,
\end{equation}
where $P$ has the original momentum law and $G$ is an independent centered Gaussian of an arbitrary positive definite covariance $V$. The ancillary position covariance is $(n+1/2)^2 V^{-1}$.

\begin{lemma}\label{l:filter}
Almost every conditional first output given $Y=y$ is again a trace-norm limit of a finite-energy minimizing sequence. Its momentum law is that of $U$ given $Y=y$. Its position law is independent of $y$ and equals the law of $cQ+sG'$ for an independent centered Gaussian $G'$ of covariance $(n+1/2)^2 V^{-1}$.

Perform a second such mixing with another thermal partner and condition this time on the second \emph{position}. Almost every resulting state has finite energy and attains the minimum of $\calJ_\lambda$.
Both assertions hold also in the reverse order of the two measurements.
\end{lemma}

\begin{proof}
Purify a sequence converging in trace norm and its limit by vector-valued momentum amplitudes $u_j\to u$ in $L^2$. For example use the kernels of the positive square roots, which converge in Hilbert--Schmidt norm. Indeed operator-norm convergence of the square roots gives weak Hilbert--Schmidt convergence by finite-rank testing and their norms are one. A purification $b$ of the ancillary state can be chosen to be a Gaussian kernel by Mehler's formula, including the vacuum case.
In particular $\|b(v)\|^2$ is the measured Gaussian density. The functions $b$, $\nabla b$ and $|v|b$ are bounded in the norm of the purifying space, in either representation.

After measurement of $Y$ the unnormalized conditional momentum amplitude in the variable $w$ is
\begin{equation}\label{e:post}
                u_j(cw-sy)\otimes b(sw+cy).
\end{equation}
For fixed $y$ this is a continuous map on $L^2$ into the space with norm $\|(1+|w|)\,\cdot\,\|_2$. Indeed the second factor absorbs the weight and the first contributes a dilation by $c$. The squared norm is the outcome density. Its limit is strictly positive for every $y$ by positivity of the Gaussian. Thus normalized conditional states converge in trace norm.

The unconditioned joint state is a minimizing sequence on $2d$ modes. By Proposition~\ref{p:identity}, the average excess of the conditional first outputs tends to zero. Pass to a subsequence on which these averages are summable. Fubini's theorem and pointwise convergence of the densities to positive limits show that the conditional costs converge to the minimum for almost every $y$.
The joint law of the first position and $Y$ is a product in the limit. Indeed the mutual information tends to zero by \eqref{e:identity}, and trace-norm convergence gives total variation convergence of the measured laws. This proves the assertion on the position law. The momentum assertion follows from \eqref{e:post}.

Fix a first outcome in the full-measure set just obtained. In position coordinates the first conditional amplitudes now converge in $H^1$ by the weighted estimate and Plancherel. The second selection has the form \eqref{e:post} in these coordinates with fixed outcome $x$ and a new Gaussian. Besides controlling the position weight it is continuous from $H^1$ to $H^1$ by the product rule and the bounds on the new Gaussian and its derivatives. The second normalized amplitudes therefore have uniformly bounded energy for each fixed pair of outcomes.
Applying the first part again gives conditional minimizing sequences for almost every $x$. Lemma~\ref{l:compact} makes the limits actual minimizers. All arguments are unchanged after Fourier transformation.
\end{proof}

\subsection{Gaussian noise and the posterior covariance}

We use a first-order expansion with a short proof. If a centered random vector $W$ has a finite exponential moment of $|W|^2$ at some positive parameter, and $Z$ is an independent standard Gaussian, then
\begin{equation}\label{e:noise}
       h(Z+t^{-1/2}W)=h(Z)+\frac{\bbE|W|^2}{2t}+O_W(t^{-2})
                 \qquad(t\to\infty).
\end{equation}
In fact the discrepancy from the first two terms is minus the relative entropy of the noisy law from the standard Gaussian. If its density is $p$ and the standard density is $\varphi$, then
\[
 \calD(p\|\varphi)\le\int p^2/\varphi-1
    =\bbE\exp(\langle W,W'\rangle/t)-1=O_W(t^{-2}),
\]
where $W'$ is an independent copy. The identity follows by multiplying two translated Gaussian densities and integrating. The linear term vanishes by centering and the exponential moment bounds the Taylor remainder.

\begin{proposition}\label{p:marginal}
The two measured laws of $\rho$ are Gaussian.
\end{proposition}
\begin{proof}
Keep the first mixing in \eqref{e:rotate} fixed. Write $U_y$ for a random vector with the conditional law of $U$ at $Y=y$. It has some exponential moment of $|U_y|^2$ for every $y$. Indeed its density is proportional to
\[
                     k(cw-sy)\,\varphi_V(sw+cy)
\]
with $\varphi_V$ the centered Gaussian density of covariance $V$ and $k$ the original momentum density.

Use fixed positive rotation coefficients $c',s'$ for the second mixing, with a new partner of momentum covariance $tM$ for any $M>0$. Condition on the second position $x$.
The resulting position law depends on $x$ alone since the position law after the first step is independent of $y$. By the other assertion in Lemma~\ref{l:filter}, the resulting momentum law is that of
\[
                          c' U_y+s'\sqrt t\,M^{1/2} Z
\]
and depends on $y$ alone.
The joint outcome density is positive almost everywhere because each step adds a nondegenerate Gaussian.
The sum of these two differential entropies equals $d a(n)$ for almost every pair $(x,y)$ by \eqref{e:support} and strict convexity.
A sum of a function of $x$ and a function of $y$ can be constant almost everywhere only if each is constant almost everywhere.

Let $t$ tend to infinity through the integers. Subtract the entropy of $s'\sqrt{t}\,M^{1/2}Z$ from that of the displayed momentum and multiply by $t$. By \eqref{e:noise} the limit is
\[
                \frac{(c')^2}{2(s')^2}\Tr\big(M^{-1}\Cov U_y\big).
\]
No uniform error in $y$ is needed. Use a finite list of positive definite $M$ whose inverses span the real symmetric matrices. On a common set of full measure $\Cov U_y$ is constant.

Put $\Sigma=c^2 V$. The density $p_Y$ is the convolution of the law of $-sP$ with $\varphi_\Sigma$. Differentiating the convolution twice gives
\begin{equation}\label{e:tweedie}
       \nabla^2\log p_Y(y)=
          -\Sigma^{-1}+s^2 c^2 \Sigma^{-1}(\Cov U_y)\Sigma^{-1}.
\end{equation}
Indeed the gradient is the conditional mean of $-\Sigma^{-1}(y+sP)$.
The Hessian adds the conditional covariance of this score to $-\Sigma^{-1}$, and $P=cU-sY$.
Differentiation is justified by the bounded Gaussian derivatives and all conditional moments here are finite. The Hessian is continuous, hence constant everywhere. Integrability makes the quadratic part of the logarithm negative definite. Thus $Y$ is Gaussian. Dividing its characteristic function by the Gaussian factor in \eqref{e:rotate} proves the same for $P$. The original momentum law is absolutely continuous, so this Gaussian is nondegenerate.
Reversing the two measurements proves the assertion for $Q$.
\end{proof}

\subsection{Identification of the state}

\begin{proof}[Completion of the proof of Theorem~\ref{t:sharp}]
Remove the means by displacement. Let $A,B$ be the two positive definite covariance matrices.
First apply $A^{-1/2}$ to position, then an orthogonal matrix diagonalizing $A^{1/2}BA^{1/2}$, with eigenvalues $v_j^2$. A final diagonal scaling by $\sqrt{v_j}$ in position makes both covariances equal to $\operatorname{diag}(v_1,\ldots,v_d)$. The two laws are Gaussian by Proposition~\ref{p:marginal}, so
\[
              h(Q)+h(P)=\sum_{j=1}^d a(v_j-1/2).
\]
The $j$th mode has energy $2v_j$, hence $v_j\ge1/2$. Subadditivity and the one-mode Gibbs bound give
$S(\rho)\le\sum_j g(v_j-1/2)$.
For $\lambda=\lambda(n)$ we obtain
\[
  m_d(\lambda,0)=\calJ_\lambda(\rho)
    \ \ge\ \sum_j [a(v_j-1/2)-\lambda g(v_j-1/2)]
    \ \ge\ m_d(\lambda,0).
\]
Each $v_j$ must equal $n+1/2$ by uniqueness of the one-mode minimum.
For $\lambda>0$ equality in the Gibbs and subadditivity bounds forces the thermal product. Equivalently the relative entropy to that product is zero. At $\lambda=0$ the total energy is the ground energy and the ground space is one-dimensional.
Undo the change of variables and the displacement. Conversely these transformations preserve the cost and the product attains it.
\end{proof}

\section{Trace and relative entropy inequalities}\label{s:dual}

\subsection{A sharp partition function bound}

The Gibbs variational principle turns the supporting lines into a trace inequality. The parameter is important. At inverse temperature one, the corresponding bound is the Golden--Thompson estimate for a sum of a position potential and a momentum potential. At every larger inverse temperature we obtain a sharp bound in terms of the same two integrals.

\begin{theorem}\label{t:trace}
Let $V,W$ be real measurable functions on $\R^d$, bounded below, with
\[
           0<A=\int e^{-V(x)}\dd x<\infty,\qquad
           0<B=\int e^{-W(p)}\dd p<\infty .
\]
Assume that the intersection of the form domains of $V(Q)$ and $W(P)$ is dense. Let $H$ be the self-adjoint operator of their form sum. For $\beta>1$ take $n>0$ determined by
$\beta=(n+1/2)\log(1+1/n)$ and put $v=n+1/2$. Then
\begin{equation}\label{e:trace}
       \Tr e^{-\beta H}
           \le (AB)^\beta \exp\{d[g(n)-\beta\log(2\pi e v)]\}.
\end{equation}
Equality holds precisely when $A^{-1}e^{-V}$ and $B^{-1}e^{-W}$ are Gaussian densities with covariance matrices $vM$ and $vM^{-1}$ for some positive definite $M$, with arbitrary means.
\end{theorem}

\begin{proof}
A state with finite form energy satisfies \eqref{e:hyp}. Indeed on $\{f\le 1\}$ we have
$-f\log f\le f V_++e^{-V}/e$, by maximizing $u\log(e^{-V}/u)$ over $u\ge0$. The momentum estimate is the same.
Theorem~\ref{t:sharp} and \eqref{e:support} therefore give, with $\lambda=1/\beta$,
\begin{align*}
 \Tr \rho H+\log(AB)-\lambda S(\rho)
       &=\calJ_\lambda(\rho)+\calD(f\|e^{-V}/A)+\calD(k\|e^{-W}/B)\\
       &\ge d\,[a(n)-\lambda g(n)].
\end{align*}
Each bounded spectral interval of $H$ has finite-dimensional spectral subspace. Otherwise a uniform state on an arbitrarily large orthonormal family in such a subspace contradicts this inequality.
On successive finite spectral subspaces use the normalized restrictions of $e^{-\beta H}$ and pass to the limit to get \eqref{e:trace}.

The Gibbs state has finite form energy by the same bound at any intermediate inverse temperature in $(1,\beta)$. Equality thus forces both relative entropies to vanish and the state to have the form in Theorem~\ref{t:sharp}. This gives exactly the specified pair of Gaussian laws. Conversely the associated displaced, linearly transformed thermal product realizes equality in the variational estimate, so its variational value and \eqref{e:trace} force the stated trace.
\end{proof}

\subsection{A randomly chosen position or momentum measurement}

Let $\gamma_v$ be the centered Gaussian density of covariance $v\Id$ on $\R^d$ and set $\omega=\tau_n^{\otimes d}$ for $n>0$. Here $v=n+1/2$.
Consider a measurement channel $\mathsf M$ that uses a fresh independent coin. It reports the choice and the measured vector. With probability $r$ it measures $Q$ and adds centered independent Gaussian noise of covariance $\sigma_Q^2\Id$. Otherwise it measures $P$ and adds noise of covariance $\sigma_P^2\Id$. We allow either noise to vanish.

\begin{theorem}\label{t:sdpi}
The sharp relative entropy contraction at $\omega$ is
\begin{equation}\label{e:factor}
 \sup_{0<\calD(\rho\|\omega)<\infty}
 \frac{\calD(\mathsf M\rho\|\mathsf M\omega)}{\calD(\rho\|\omega)}
     =\lambda(n)\max\left\{
               \frac{rv}{v+\sigma_Q^2},
               \frac{(1-r)v}{v+\sigma_P^2}
                         \right\}.
\end{equation}
Translations of the reference in a maximizing direction attain the ratio.
\end{theorem}

\begin{proof}
Finite relative entropy implies finite energy. Indeed, test the Gibbs variational inequality relative to $\omega$ against a small positive multiple of the truncated oscillator Hamiltonian. The exponential moment is bounded uniformly in the truncation since $\omega$ is thermal.
Writing $\ell=\log(1+1/n)$, we have
\begin{align*}
 \calD(\rho\|\omega)
      &= d g(n)-S(\rho)+\tfrac\ell2(\calE(\rho)-2dv),\\
 \calD(f\|\gamma_v)+\calD(k\|\gamma_v)
      &=d a(n)-h(Q)-h(P)+\tfrac1{2v}(\calE(\rho)-2dv).
\end{align*}
Since $\lambda(n)\ell=1/v$, \eqref{e:support} gives
\begin{equation}\label{e:sdpi}
       \calD(f\|\gamma_v)+\calD(k\|\gamma_v)
                    \le\lambda(n)\calD(\rho\|\omega).
\end{equation}
In particular with a fair coin and no noise the factor is $\lambda(n)/2$ and equality in \eqref{e:sdpi} has the full classification of Theorem~\ref{t:sharp} at occupation $n$.

For an independent standard Gaussian $Z$ and a random vector $X$ with density $f$, concavity of the logarithm after the entropy power inequality~\cite{Stam} gives
\[
 h(\sqrt u X+\sqrt{1-u}\sqrt v Z)
                \ge u h(X)+(1-u) h(\gamma_v),\qquad 0\le u\le1 .
\]
The quadratic contribution to relative entropy interpolates linearly in this formula. Setting $u=v/(v+\sigma^2)$ and rescaling gives
\[
 \calD(\operatorname{law}(X+\sigma Z)\|\gamma_{v+\sigma^2})
             \le\frac{v}{v+\sigma^2}\calD(f\|\gamma_v).
\]
Apply it to both outputs, take the weighted average and use \eqref{e:sdpi}.
A displacement by $b$ in position alone gives input relative entropy $\ell |b|^2/2$ and output relative entropy $r|b|^2/(2(v+\sigma_Q^2))$. A pure momentum displacement gives the second term in the maximum.
\end{proof}

\section{Two product measurements with one shared choice}\label{s:pair}

The same conditioning argument handles different thermal references and different detectors on the separate modes. What matters here is the use of a single coin for the entire system.
For example, on two modes the only possible joint measurements could be position on both and momentum on both. Independent choices would also measure position on one and momentum on the other.

Schwonnek~\cite[Proposition~1]{Sch} established additivity of the minimum weighted Shannon entropy sum for two local nondegenerate projective measurements. We give a relative entropy form for arbitrary pairs of measurements, including detectors with noise.
For a faithful reference $\omega$ and two measurements $M,N$, put
\[
  \eta_r(M,N\mid\omega)
     =\sup_{\rho}\frac{r\calD(M\rho\|M\omega)
                      +(1-r)\calD(N\rho\|N\omega)}
                         {\calD(\rho\|\omega)} .
\]
As in Theorem~\ref{t:sdpi}, the denominator is finite and strictly positive. Measurements have classical outputs in standard Borel spaces and $0\le r\le1$.

\begin{theorem}\label{t:pair}
Let the systems be finite in number, with separable Hilbert spaces of dimensions at least two, and let each $\omega_i$ be any faithful state. Then
\begin{equation}\label{e:pair}
 \eta_r\left(\bigotimes_i M_i,\bigotimes_i N_i
                   \,\middle|\,\bigotimes_i\omega_i\right)
       =\max_i \eta_r(M_i,N_i\mid\omega_i).
\end{equation}
\end{theorem}

\begin{proof}
Two blocks suffice. Independence of all other inputs in their reference states gives the lower bound. For the upper bound take first an input supported on a product of finite spans of eigenvectors of the two references. Keep the full references when computing all relative entropies.

Use finite outcome partitions first, writing $C=M_A$ and $D=N_B$ for the corresponding records. These now need only be positive operator valued measurements. One still has
\begin{equation}\label{e:mutual}
  I(A:B)-I(A:D)-I(C:B)+I(C:D)\ge0.
\end{equation}
Indeed represent the channel on $B$ by an isometry with output $D$ and environment $F$. The difference $I(A:B)-I(A:D)$ is $I(A:F|D)$.
Applying the measurement on $A$ decreases this to $I(C:F|D)=I(C:B)-I(C:D)$ by strong subadditivity. The finite entropy assumptions ensure that the chain rule is applicable, since $D$ is finite and $S(DF)=S(B)$.

Write $L_{AB}$ for the numerator of the joint quotient and $L_A,L_B$ for the one-block numerators at the same $r$. The chain rule with product reference laws yields
\begin{align*}
 L_{AB}(\rho_{AB})
    &=\bbE_D L_A(\rho_{A|D})+\bbE_C L_B(\rho_{B|C})-I(C:D).
\end{align*}
For example, in the first branch conditioning the first outcome on $D$ adds $I(C:D)$, while conditioning the second on $C$ is the ordinary chain rule. The other branch exchanges the roles. On the input side,
\begin{align*}
  &\bbE_D \calD(\rho_{A|D}\|\omega_A)
       +\bbE_C \calD(\rho_{B|C}\|\omega_B)\\
  &\qquad=\calD(\rho_{AB}\|\omega_A\otimes\omega_B)
                  -I(A:B)+I(A:D)+I(C:B)\\
  &\qquad\le\calD(\rho_{AB}\|\omega_A\otimes\omega_B)+I(C:D).
\end{align*}
Take $\eta$ equal to the larger one-block coefficient for the original measurements. It bounds the coefficients after partitioning as well, and $\eta\le1$ by data processing. Consequently
\[
 L_{AB}(\rho_{AB})\le
      \eta\calD(\rho_{AB}\|\omega_A\otimes\omega_B)-(1-\eta)I(C:D).
\]
The estimate passes to the original measurements by the partition formula for classical relative entropy.

Finally let $T$ increase strongly to the identity through products of finite spectral cutoffs for the two references, and write $\omega=\omega_A\otimes\omega_B$. For an arbitrary input at finite relative entropy set $p=\Tr(T\rho)$ and $\rho_T=T\rho T/p$ when $p>0$. Pinching into $T$ and $1-T$ preserves $\omega$. The block formula and data processing therefore give
\[
          p\calD(\rho_T\|\omega)
                   \le\calD(\rho\|\omega)+h_2(p),
\]
where $h_2$ is binary entropy. Indeed the other normalized block contributes a nonnegative relative entropy and separating the two weights costs $h_2(p)$.
Now $p\to1$ and $\rho_T\to\rho$ in trace norm. Lower semicontinuity on the output side proves the bound for $\rho$. This proves \eqref{e:pair}.
\end{proof}

For one-mode thermal references of occupations $n_j>0$, a simultaneous choice between all positions and all momenta, and independent additive centered Gaussian detector noises within each branch, the sharp coefficient is therefore
\[
 \max_j \lambda(n_j)\max\left\{
      \frac{rv_j}{v_j+\sigma_{Q,j}^2},
      \frac{(1-r)v_j}{v_j+\sigma_{P,j}^2}\right\},
           \qquad v_j=n_j+1/2 .
\]
A displacement of one mode attains it, even when arbitrary entangled inputs are allowed.

The proof also gives the additive minimum for arbitrary finite-outcome measurements on finite-dimensional systems with an input entropy term. Namely, for $0\le u\le1$ and any Hermitian $K$, define
\[
    B(M,N,K)=\inf_\rho
       \{r H(M\rho)+(1-r)H(N\rho)-u S(\rho)+\Tr(\rho K)\},
\]
where $H$ is Shannon entropy. With $K=K_A\otimes I+I\otimes K_B$ one has
\[
 B(M_A\otimes M_B,N_A\otimes N_B,K)
          =B(M_A,N_A,K_A)+B(M_B,N_B,K_B).
\]
In fact the excess of the joint cost over the two mean conditional costs is
\[
 (1-u)I(C:D)+u[I(A:B)-I(A:D)-I(C:B)+I(C:D)]
\]
by the ordinary chain rules, and \eqref{e:mutual} makes it nonnegative. Product inputs give the other direction.

The restriction to two branches matters. The Pauli example of G\"uhne in \cite[Remark~4]{Sch} also gives a failure for the relative entropy quotient. Use the three Pauli measurements with equal probabilities and the maximally mixed reference on a qubit. For Bloch vector $b$, the input relative entropy is
\[
             F(|b|),\qquad
 F(x)=\sum_{m\ge1}\frac{x^{2m}}{2m(2m-1)} .
\]
The output relative entropy is $\sum_{j=1}^3 F(b_j)/3\le F(|b|)/3$, with equality on an axis. On two qubits the singlet has perfectly anticorrelated outcomes in each shared basis. Its quotient is $\log 2/(2\log 2)=1/2$.

\section{Stationarity and equality for Gaussian measurements}\label{s:balance}

The freedom to squeeze the position and momentum minimizers disappears as soon as both detectors have positive noise. For several measurements there can be noisy and noiseless directions at the same time. We give a criterion for attainment and determine all the optimizers when the measurements with removable noise together see every direction. We use the relative entropy comparison and the Gaussian replacement theorem of~\cite{Nie}. The issue here is to determine the original state when replacement preserves the minimum.

\subsection{The measurements and their Gaussian costs}

Let $R=(Q_1,P_1,\ldots,Q_d,P_d)^T$ and let $J$ have diagonal blocks
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
For each of finitely many measurements $Y_j$ on this system take a real $m_j$ by $2d$ matrix $B_j$ and real symmetric noise matrix $N_j$ with
\begin{equation}\label{e:detectors}
 \bbE_\rho e^{iz^TY_j}
    =e^{-z^TN_jz/2}\Tr(\rho e^{iz^TB_jR}),\qquad
 C_j:=N_j-\tfrac i2 B_jJB_j^T\succeq0 .
\end{equation}
The measurements are evaluated on separate copies of the same state. We omit deterministic coordinates, so $\ker N_j\cap\ker B_j^T=0$. Every outcome has a density $p_j$, as a Lebesgue null set gives an effect of expectation zero in a faithful thermal state. We call $j$ \emph{strict} if $C_j\succ0$. Equivalently one can subtract a small positive multiple of the identity from $N_j$ and still have a measurement. Write $A$ for the set of strict indices. Our spanning hypothesis for the equality and attainment theorems is
\begin{equation}\label{e:cover}
                    \bigcap_{j\in A}\ker B_j=\{0\}.
\end{equation}
The other measurements may include exact quadratures.

Fix $c_j>0$ and put $F(\rho)=\sum_j c_j h_\rho(Y_j)$. Our domain consists of states with $S(\rho)<\infty$ and $\int(-p_j\log p_j)_+<\infty$ for each $j$. We impose no moment bound. Write
\[
 m(s)=\inf_{S(\rho)=s} F(\rho),\qquad s\ge0 .
\]
The centered Gaussian state $\sigma_V$ of covariance $V$ exists for $V+iJ/2\succeq0$. We use
\begin{align}
 W_j(V)&= B_jVB_j^T+N_j,\qquad
 G_D(V)=\sum_{j\in D} c_j B_j^T W_j(V)^{-1}B_j, \label{e:weights}\\
 f(V)&=F(\sigma_V)=\tfrac12\sum_j c_j\log\det(2\pi e W_j(V)),\notag\\
 s(V)&=S(\sigma_V)=\sum_{l=1}^d g(\nu_l-1/2),\notag
\end{align}
where $\nu_l$ are the symplectic eigenvalues. We omit the subscript on $G$ for the whole family and initially assume $\bigcap_j\ker B_j=0$, so $G(V)\succ0$.

For a faithful Gaussian state, all $\nu_l>1/2$. Its Gibbs matrix $\beta(V)$ is defined by $-\log\sigma_V=\mathrm{const}+R^T\beta(V)R/2$. In symplectic coordinates with covariance blocks $\nu_l I_2$, the corresponding blocks of $\beta$ are
$\log((\nu_l+1/2)/(\nu_l-1/2))I_2$. The differential identities are
\begin{equation}\label{e:gradients}
             2\,df(V)[H]=\tr G(V)H,\qquad
             2\,ds(V)[H]=\tr\beta(V)H .
\end{equation}
The second follows by comparing Gaussian relative entropies in both directions. The two linear bounds on the increment of $s$ use the Gibbs matrices at the endpoints, which vary continuously in the faithful cone.

\begin{proposition}[Stationary covariances]\label{p:balance}
A Gaussian state minimizes $F$ at its entropy precisely in one of the following two cases.
\begin{enumerate}
\item It is faithful and for some $\lambda>0$,
\begin{equation}\label{e:balance}
                            G(V)=\lambda\beta(V).
\end{equation}
\item It is pure and in symplectic coordinates where $V=I/2$,
\begin{equation}\label{e:pure}
                            G(I/2)J=JG(I/2).
\end{equation}
\end{enumerate}
In the second case put $\lambda=0$. In either case, throughout the domain,
\begin{equation}\label{e:plane}
              F(\rho)-f(V)\ge\lambda(S(\rho)-s(V)).
\end{equation}
\end{proposition}

\begin{proof}
A minimum with a pure mode and a mixed mode is impossible. In Williamson coordinates raise the first occupation from zero to $\epsilon$ and reduce an occupation $n>0$ by $g(\epsilon)/g'(n)+o(g(\epsilon))$ to preserve the entropy. Each occupation derivative of $f$ is positive by \eqref{e:gradients}. Since $\epsilon=o(g(\epsilon))$, the cost decreases. In the faithful case the Lagrange multiplier equation is \eqref{e:balance}, and positivity gives $\lambda>0$. At a pure covariance take $V=I/2$ by a symplectic change of variables, transforming the $B_j$ at the same time. The curves $e^{tH}V e^{tH}$ for symmetric $H$ with $HJ+JH=0$ give $\tr G(V)H=0$. The commuting and anticommuting parts are orthogonal under the trace pairing, which gives \eqref{e:pure}.

For sufficiency, let $\gamma_W$ denote the centered Gaussian law of covariance $W$. We use the one-input case of~\cite[Theorem~3.1]{Nie}. With a faithful reference $\sigma_T$, the inequality
\begin{equation}\label{e:comparison}
 \sum_{j\in D}c_j\calD(p_j\|\gamma_{W_j(T)})
                   \le b\,\calD(\rho\|\sigma_T)
\end{equation}
holds for all finite-energy states if and only if $G_D(T)\preceq b\beta(T)$, for $b\ge0$. For all outputs, expansion gives
\begin{equation}\label{e:expand}
 F(\rho)-f(T)\ge b(S(\rho)-s(T))
 +\tfrac12\tr\big[(G(T)-b\beta(T))(M_\rho-T)\big],
\end{equation}
where $M_\rho$ is the real symmetrized second moment matrix, including the mean. For \eqref{e:balance} take $T=V$ and $b=\lambda$.

In \eqref{e:pure} put $G_0=G(I/2)$ and take the faithful reference with $\beta(T_t)=tG_0$. Since $G_0$ commutes with $J$, an orthogonal symplectic transformation diagonalizes it into blocks $\kappa_l I_2$, $\kappa_l>0$. Thus $T_t$ has blocks $(1/2+1/(e^{t\kappa_l}-1))I_2$ in these coordinates. In particular $T_t\succeq I/2$ and $G(T_t)\preceq G_0$. Set $b=1/t$ in \eqref{e:expand} and pass to the limit as $t\to\infty$ for each fixed finite-energy input.

In both cases the simultaneous finite-energy approximation in~\cite[Lemma~8.1]{Nie} gives convergence of $S$ and each output entropy under the stated integrability hypotheses, allowing $-\infty$ at an output. This proves \eqref{e:plane} and rules out $-\infty$ there.
\end{proof}

\subsection{Removing part of the noise}

We give the equality argument for the entropy power inequality in the precise form needed below. We use the triangular transport proof of Rioul~\cite{Rioul}. The Gaussian component in the first variable allows us to apply the change of variables without tail assumptions.

\begin{lemma}\label{l:noise}
Let the law of $X$ on $\R^m$ be a convolution with a nondegenerate Gaussian, and let $Z$ be an independent standard Gaussian. Let $0<a<1$ and $b=1-a$. If $h(\sqrt a X+\sqrt b Z)$ is finite, then $h(X)$ is finite and
\[
       h(\sqrt a X+\sqrt b Z)\ge a h(X)+b h(Z).
\]
Equality holds exactly for translates of the standard Gaussian.
\end{lemma}

\begin{proof}
Both densities are bounded. Convolution increases entropy, by Jensen's inequality applied to $x\log(M/x)$ with $M$ an upper bound on the density before convolution. This proves finiteness for $X$ after undoing the scaling.

Write $X=T(U)$ in law for independent standard Gaussian vectors $U,Z$, using successive conditional quantiles in coordinate order. The map $T$ is triangular, with $T_i$ strictly increasing in its last argument $u_i$. All marginal densities are positive continuous Gaussian convolutions, so the one-dimensional substitutions have continuous positive derivatives $t_i=\partial_iT_i$. The substitutions give
$\bbE\log\prod_i t_i(U)=h(X)-h(U)$, with the logarithm of the product integrable, since it is the difference of the log densities at $U$ and $T(U)$.

Put $L=\sqrt a U+\sqrt b Z$, $K=-\sqrt b U+\sqrt a Z$, independent standard Gaussians. Given $K=k$, the output is the increasing triangular image of $L$ under
\[
      T_k(l)=l+\sqrt a\,(T-\Id)(\sqrt a\,l-\sqrt b\,k).
\]
Its diagonal derivatives are $a t_i+b$. These substitutions are onto because of the positive linear term $b l_i$. Hence, with $Y=T_K(L)$,
\[
 h(Y)\ge h(Y\mid K)
       =h(L)+\bbE\log\prod_i(a t_i(U)+b)
       \ge h(L)+a\,\bbE\log\prod_i t_i(U).
\]
For the first two steps the conditional densities are bounded by $b^{-m}$ times the maximum of the standard Gaussian density. The conditional entropy is bounded below and is finite on average by the finite cross entropy against the marginal of $Y$. The last step is concavity of the logarithm.

Equality gives independence of $Y$ and $K$. The increasing triangular map between the standard Gaussian and any fixed positive density is unique almost everywhere, by successive conditional quantiles. Thus $T_k(l)$ is independent of $k$ for almost every pair $(l,k)$. Fixing one such $l$ shows that $T-\Id$ is constant almost everywhere. The converse follows by direct substitution.
\end{proof}

Fix a covariance $V$. For $j\in A$ change the detector and weight to
\begin{equation}\label{e:change}
 N_j^-=N_j-(1-a)W_j(V),\qquad c_j^-=a c_j,
\end{equation}
leaving the other indices unchanged. Choose $a<1$ close enough to one that all the changed detectors remain strict. Their reference covariances are $aW_j(V)$, so the new $G$ at $V$ is exactly the old one. Write $Y_j^-$ for a changed outcome. The original law is its convolution with $\gamma_{(1-a)W_j(V)}$. Apply Lemma~\ref{l:noise} to $X=a^{-1/2}W_j(V)^{-1/2}Y_j^-$. The strictness of the changed detector supplies the required Gaussian component. Whenever the original entropy is finite, we obtain
\begin{equation}\label{e:strictnoise}
 h(Y_j)-h(\gamma_{W_j(V)})
    \ge a \big[h(Y_j^-)-h(\gamma_{aW_j(V)})\big].
\end{equation}
Equality requires $Y_j^-$ to be a translate of $\gamma_{aW_j(V)}$. In particular $Y_j$ then has the reference covariance.

\begin{theorem}[Equality at a stationary covariance]\label{t:cover}
Suppose \eqref{e:cover} holds and $V$ satisfies either condition in Proposition~\ref{p:balance}. The equality states in \eqref{e:plane} are precisely the displacements of $\sigma_V$.
\end{theorem}

\begin{proof}
The same covariance and slope give \eqref{e:plane} for the changed measurements, by invariance of $G(V)$. Summing \eqref{e:strictnoise} shows that equality requires equality at every strict index. Thus all strict outputs are Gaussian translates with the prescribed covariances.

This already implies finite energy. In each scalar row direction divide the characteristic function in \eqref{e:detectors} by the Gaussian factor to obtain a Gaussian law of that quadrature, allowing variance zero. These rows span by \eqref{e:cover}. To see the domain implication, write a spectral decomposition of $\rho$. For each eigenvector of positive weight the row operators applied distributionally belong to $L^2$. Each $Q_i$ and $P_i$ is a fixed linear combination of those operators. Squaring and summing with the spectral weights gives finite energy. Displace to mean zero. Every strict output now agrees with the reference law.

Put $D=A^c$. In the faithful case $G_A(V)\succ0$, hence $G_D(V)\preceq(\lambda-\delta)\beta(V)$ for some $0<\delta<\lambda$. Expansion at equality in \eqref{e:plane} gives equality in \eqref{e:comparison} for the full family at $b=\lambda$. The strict terms vanish, so applying \eqref{e:comparison} to $D$ with $b=\lambda-\delta$ forces $\calD(\rho\|\sigma_V)=0$.

In the pure case work in the coordinates of \eqref{e:pure}. For some $0<\delta<1$,
$G_D(T_t)\preceq G_D(I/2)\preceq(1-\delta)G_0$. Apply \eqref{e:comparison} to $D$ with $b=(1-\delta)/t$. The limit of the left side is the sum of all output divergences at $I/2$, since the omitted terms vanish there. By $F(\rho)=f(I/2)$ this sum is
\[
                 E=\tfrac12\tr G_0(M_\rho-I/2).
\]
The limit on the right is $(1-\delta)E$. Therefore $E=0$, since $E$ is nonnegative. In the passive coordinates above, $E$ is a sum of mean occupation numbers with positive coefficients $\kappa_l$. Its vanishing characterizes the vacuum. Conversely all the stated displacements give equality.
\end{proof}

\section{Attainment and the entropy curve}\label{s:ranks}

The comparison in~\cite[Theorems~8.2 and~9.1]{Nie} determines the infimum by Gaussian optimization and tests its finiteness by ranks. A zero rank difference gives a noncompact family of covariances of bounded cost. This alone leaves open whether there is a minimum elsewhere. We show that under \eqref{e:cover} a zero difference always precludes attainment. We also determine the curvature and the low-entropy asymptotics when the minimum exists.

For real subspaces $U,L$ with $JL\subseteq U\subseteq L^\perp$ set
\begin{align}
 E_j(L)&=\{z:N_jz=0,\ B_j^Tz\in L\},\notag\\
 r(U,L)&=\sum_j c_j\big(\dim B_jU-\dim E_j(L)\big).
 \label{e:ranks}
\end{align}
Thus $JL\subseteq L^\perp$, so $L$ is isotropic. For prescribed entropy the test pairs are $(JL,L)$.

\begin{theorem}[Attainment and curvature]\label{t:rank}
Assume \eqref{e:cover}. Exactly one of the following alternatives holds, simultaneously at every $s\ge0$.
\begin{enumerate}
\item If some $r(JL,L)<0$, then $m(s)=-\infty$.
\item If all $r(JL,L)\ge0$ and one vanishes for $L\ne0$, then $m(s)$ is finite and unattained.
\item If $r(JL,L)>0$ for every nonzero isotropic $L$, then the minimizers are precisely the displacements of a unique centered Gaussian $\sigma_{V_s}$. Its covariance is pure at zero and faithful at every positive entropy. Both $V_s$ and $m(s)$ are real analytic for $s>0$, with $m''(s)>0$.
\end{enumerate}
In the third case $m'$ increases from zero onto $(0,\lambda_c)$ on the positive half-line, where
\begin{equation}\label{e:lambdac}
          \lambda_c=\min_{\dim U>\dim L}
               \frac{r(U,L)}{\dim U-\dim L}
\end{equation}
uses the same subspace conditions as \eqref{e:ranks}. The infimum of $F-\lambda S$ for $\lambda\ge0$ is attained at a unique centered state up to displacement for $\lambda<\lambda_c$, finite and unattained at $\lambda_c$, and $-\infty$ above $\lambda_c$.
\end{theorem}

When all $N_j\succ0$, the third case always holds under \eqref{e:cover}. Indeed all $E_j$ vanish and the threshold simplifies to
$\min_{U\ne0}\sum_j c_j\dim B_jU/\dim U$ by taking $L=0$.
For a one-mode example with a transition, measure $Q$ exactly with weight $u>0$, and measure $Q+Z$ and $P+Z$ with unit weights and independent standard Gaussian noise on each use. For $L$ the position axis, $r(JL,L)=1-u$. Every other isotropic line has positive difference. At $u=1$ the lower bound is finite at every entropy, yet no state attains it.

\begin{proof}[Proof of Theorem~\ref{t:rank}]
We first explain why every admissible input has a Gaussian competitor at the same entropy with no larger entropy at any output, even in the absence of moments. Apply~\cite[Lemma~8.1 and Theorem~1.1]{Nie} in order. For finite-energy approximants with convergent input and output entropies, choose the simultaneous Gaussian replacements and denote their covariances by $V_k$. For each $j\in A$ the determinants of $W_j(V_k)$ are bounded above, and $W_j(V_k)\succeq N_j\succ0$. Thus each $B_jV_kB_j^T$ is bounded. By \eqref{e:cover} so is $V_k$, since $\sum_{j\in A}B_j^TB_j\succ0$. A subsequence converges to a physical covariance. Gaussian entropies are continuous there and give the claimed competitor. In particular each individual output entropy of the input is finite.

The finiteness test and existence of a Gaussian minimum in the strict case follow from~\cite[Theorem~9.1]{Nie}, with one input and zero covariance penalty. If an arbitrary state attains a finite minimum, its Gaussian competitor does too. Let $V$ be such a minimizing covariance. Proposition~\ref{p:balance} gives a supporting plane. After the change \eqref{e:change} the plane still holds with the new cost at $V$, so the changed infimum at fixed entropy is finite. But the new rank difference at $(JL,L)$ is
\[
                r(JL,L)-(1-a)\sum_{j\in A} c_j \dim B_jJL .
\]
The subtracted term is positive for nonzero $L$ by \eqref{e:cover}. This excludes every nontrivial zero by the same finiteness test. Theorem~\ref{t:cover} now gives the entire equality assertion in the third case.

\subsection*{The Hessian at a faithful optimum}

Let $V=V_s$ for $s>0$ and let $\lambda$ be its multiplier in \eqref{e:balance}. We use the trace inner product on real symmetric matrices. Both functions $f$ and $s$ are analytic on the faithful cone. For $s$ use
\[
   s(V)=\tfrac12\tr g\big(|iV^{1/2}JV^{1/2}|-I/2\big).
\]
The matrix inside the absolute value is invertible Hermitian, with eigenvalues $\pm\nu_l$. The positive square root and logarithm are analytic on the positive definite cone, including at repeated eigenvalues.

For a symmetric direction $H$ let $\mathcal I$ be the second derivative at zero of $\calD(\sigma_{V+tH}\|\sigma_V)$, and put
\[
 \mathcal I_j=\tfrac12\tr\!\left[
     \big(W_j(V)^{-1/2}B_jHB_j^T W_j(V)^{-1/2}\big)^2\right].
\]
These are respectively $-d^2s(V)[H,H]$ and the analogous output divergences differentiated twice. Also $\mathcal I>0$ for $H\ne0$, by data processing for the single measurement $B=I$, $N=I/2$, whose output second derivative is strictly positive.

Put $P=\sum_{j\in A}c_j\mathcal I_j$ and $T=\sum_{j\notin A}c_j\mathcal I_j$. The comparison \eqref{e:comparison} for the changed data and for the unchanged complementary indices gives respectively
\[
               T+P/a\le\lambda\mathcal I,\qquad
               T\le(\lambda-\delta)\mathcal I.
\]
Indeed the weight change contributes $a$ and the two inverse covariances contribute $a^{-2}$. For the second bound use $G_A(V)\succ0$ as in Theorem~\ref{t:cover}. Consequently the full Hessian $\mathcal Q=\nabla^2(f-\lambda s)(V)$ satisfies
\begin{equation}\label{e:hess}
  \langle H,\mathcal Q H\rangle
        =\lambda\mathcal I-T-P\ge (1-a)\delta\mathcal I .
\end{equation}
The analytic implicit function theorem applied to $\nabla f-\lambda\nabla s=0$ gives a local analytic covariance as a function of $\lambda$. Along it
\[
     \frac{d s}{d\lambda}
          =\langle\nabla s,\mathcal Q^{-1}\nabla s\rangle>0 .
\]
Each solution minimizes at its own entropy by Proposition~\ref{p:balance}. Uniqueness therefore identifies the local inverse with $V_s$. Differentiating $m(s)=f(V_s)$ gives $m'(s)=\lambda$ and $m''(s)=(ds/d\lambda)^{-1}>0$.

\subsection*{The two endpoint slopes}

The vacuum in coordinates for $V_0$ gives a global lower support by Proposition~\ref{p:balance}. Increasing one occupation by $\epsilon$ there gives $0\le m(g(\epsilon))-m(0)=O(\epsilon)$. Hence $m'(0+)=0$.

For nonzero $L$, $r(U,L)\ge r(JL,L)>0$, and for $L=0$ spanning gives positivity when $U\ne0$. The minimum in \eqref{e:lambdac} is positive and finite since only finitely many lists of dimensions occur. The slope test in~\cite[Theorem~9.1]{Nie} is
$r(U,L)\ge\lambda(\dim U-\dim L)$ for all pairs. Thus the infimum of $m(s)-\lambda s$ is finite exactly through $\lambda_c$. Since $m'$ is strictly increasing, its limit at infinity must be $\lambda_c$. A smaller limit would give an unbounded loss at $\lambda_c$, and a larger one would give finiteness above $\lambda_c$. Therefore $m(s)-\lambda_c s$ decreases strictly to a finite limit and the endpoint has no minimizer. The other slopes below it are realized at $s=0$ for $\lambda=0$ and at the unique root of $m'(s)=\lambda$ otherwise.
\end{proof}

\subsection{The first thermal excitations}

The approach to zero slope depends on the multiplicity of the lowest frequency of $G(V_0)$. Normalize $V_0=I/2$ as in Proposition~\ref{p:balance} and write $\kappa=\min_l\kappa_l$, with $q$ the number of blocks at this minimum. These numbers are unchanged by further orthogonal symplectic transformations.

\begin{theorem}\label{t:low}
Under the third alternative of Theorem~\ref{t:rank}, as $s\downarrow0$,
\begin{align}
 \frac{\kappa}{m'(s)}
        &=\log(1/s)+\log\log(1/s)+\log q+o(1),\label{e:activation}\\
 m(s)-m(0)&\sim \frac{\kappa s}{\log(1/s)}.\notag
\end{align}
\end{theorem}

\begin{proof}
The covariances $V_s$ converge to $I/2$. Indeed coercivity of the zero-slope problem follows from the strict rank inequalities for all nonzero pairs. Every limit point has zero entropy and minimum cost, hence is $I/2$.

We need a rate because the frequencies enter an exponential. First, near $V_0$ on the physical cone,
\begin{equation}\label{e:local}
           f(V)-f(V_0)\ge b_0\|V-V_0\|_{\rm F}^2
\end{equation}
for some $b_0>0$, with the Frobenius norm. To see this set
\[
 X_j=W_j(V_0)^{-1/2}B_j(V-V_0)B_j^T W_j(V_0)^{-1/2},
 \qquad P_0=\sum_{j\in A}c_j\tr X_j^2 .
\]
For the change \eqref{e:change} at $V_0$, the changed Gaussian cost difference is nonnegative by \eqref{e:plane}. Subtracting it from the original difference leaves
\[
 \tfrac12\sum_{j\in A} c_j
       [\log\det(I+X_j)-a\log\det(I+X_j/a)]\ge b_1P_0
\]
locally, since the scalar quadratic coefficient inside the brackets is $(1/a-1)/2>0$. On the other hand the strict output divergences from their reference laws have weighted sum at most $b_2P_0$ by the Gaussian divergence formula. The complementary sum is at most $(1-\delta)E$ by the limiting comparison in the proof of Theorem~\ref{t:cover}, now with $E=\tr G_0(V-I/2)/2$. Since $f(V)-f(V_0)$ equals $E$ minus the total divergence, it is also at least $\delta E-b_2P_0$. Combining the two estimates gives a positive multiple of $E$. Finally $E\ge\kappa\tr(V-I/2)/2$ by nonnegative modal occupations. The bound $\log\det(2V)\ge0$ and the scalar Taylor inequality $\log(1+x)\le x-b_3x^2$ near zero, with $b_3>0$, give \eqref{e:local}.

By the trial state with one excited mode,
\[
     m(s)-m(0)=O(g^{-1}(s))=O(s/\log(1/s)).
\]
The symplectic eigenvalues $\kappa_l(s)$ of $G(V_s)$ are locally Lipschitz functions of $V_s$ by the Hermitian matrix formula. Hence \eqref{e:local} gives $\kappa_l(s)=\kappa_l+O(\sqrt{s/\log(1/s)})$ in increasing order. Put $\lambda=m'(s)$. By \eqref{e:balance},
\[
     s=\sum_l g\!\left(\frac1{\exp(\kappa_l(s)/\lambda)-1}\right).
\]
As $x\to\infty$ the summand at argument $x$ is $(x+1)e^{-x}+O((x+1)e^{-2x})$. Taking logarithms first gives $\lambda\log(1/s)\to\kappa$ since the least frequency tends to $\kappa$. Hence $\kappa_l(s)-\kappa_l=o(\lambda)$. Substitution back gives $s=q(\kappa/\lambda)e^{-\kappa/\lambda}(1+o(1))$, proving \eqref{e:activation}. Integration of $m'$ gives the second assertion.
\end{proof}

\subsection{Compactness of near minimizers}

Convergence of the costs alone need not bound the energy. A small fraction of the mass can move very far while contributing little entropy. For the minimum of the Wehrl entropy over all states, Frank, Nicola and Tilli~\cite{FNT} obtained a quantitative bound on the distance to the coherent states. Here we prove qualitative trace-norm stability for the families in Theorem~\ref{t:rank} at each prescribed entropy, with a generally mixed target. Write $D(u)$ for the Weyl displacement through $u\in\R^{2d}$.

\begin{theorem}\label{t:stability}
Under the third alternative of Theorem~\ref{t:rank}, if $S(\rho_k)\to s<\infty$ and $F(\rho_k)\to m(s)$, then
\begin{equation}\label{e:stability}
   \inf_{u\in\R^{2d}}
       \|\rho_k-D(u)\sigma_{V_s}D(u)^*\|_1\longrightarrow0 .
\end{equation}
The same holds for every minimizing sequence of $F-\lambda S$ with $0\le\lambda<\lambda_c$, at the entropy corresponding to that slope.
\end{theorem}

We give two auxiliary arguments. First, near equality in Lemma~\ref{l:noise} forbids a splitting of positive masses far apart. Second, entropy convergence at the strict detectors controls even the singular detectors.

\begin{lemma}\label{l:nosplit}
In Lemma~\ref{l:noise} let $X_k=T_k+G$ in law, with $G$ a fixed independent nondegenerate Gaussian. Write $Y_k=\sqrt a X_k+\sqrt b Z$ with independent $Z$. Suppose $h(Y_k)$ is bounded above and the deficits
\[
            h(Y_k)-a h(X_k)-b h(Z)
\]
tend to zero. Then the laws of $X_k$ are tight after suitable translations. Along any weakly convergent translated subsequence the limiting law is a translate of the standard Gaussian.
\end{lemma}

\begin{proof}
The entropies $h(X_k)$ are bounded above. Since $h(X_k)\ge-\log\|p_{X_k}\|_\infty$, there are points at which the densities are bounded below by a common positive constant. The Gaussian convolution kernel tends to zero at infinity, so after centering at those points the laws of $T_k$ give a fixed ball mass at least $\eta>0$.

If this family were not tight, along a subsequence it would also give mass at least $\eta'>0$ beyond radii $R_k\to\infty$. In the interval $[R_k/4,R_k/2]$ choose disjoint radial intervals of length $\sqrt{R_k}$, in number tending to infinity. Some such annulus has probability tending to zero. Let $r_k$ be its midpoint and $B_k$ the binary record of $|T_k|\le r_k$. Both probabilities are bounded away from zero. Testing $|Y_k|\le\sqrt a r_k$ recovers $B_k$ with error tending to zero by the Gaussian tail bound. Hence $H(B_k\mid Y_k)\to0$ by the binary entropy bound.

Conditional on this record, the Gaussian components remain independent of $T_k$. The conditional entropies are finite by bounded densities and finite marginal entropy. Apply Lemma~\ref{l:noise} in each part. The unconditional deficit is at least
\[
     I(B_k:Y_k)-aI(B_k:X_k)
            \ge bH(B_k)-H(B_k\mid Y_k),
\]
a contradiction. This gives tightness.

For the last assertion adjust the translation of $Y_k$ by $\sqrt a$ times that of $X_k$. Along a weakly convergent subsequence, the corresponding translated $T_k$ are tight as well, by tightness of the fixed additive noise. Pass to a further limit, retaining the Gaussian convolution representation. The Gaussian convolutions have pointwise convergent uniformly bounded densities. Their entropies are lower semicontinuous by Fatou applied to $x\log(M/x)$ with a common bound $M$. Thus both limiting entropies are finite. Moreover the deficit equals
\[
 b\big(h(X_k)-h(Z)\big)+\tfrac m2\log a+I(Z:Y_k).
\]
Mutual information is lower semicontinuous under joint weak convergence by the relative entropy variational formula. The limit therefore gives equality in Lemma~\ref{l:noise}.
\end{proof}

\begin{lemma}\label{l:entropycontinuity}
Assume \eqref{e:cover}. Suppose $\rho_k\to\rho$ in trace norm and the entropies at the strict measurements converge to the corresponding finite entropies of $\rho$. Assume also that each strict output entropy is finite throughout the sequence. Then the input entropy and all other output entropies are finite and converge.
\end{lemma}

\begin{proof}
We first establish a bound for any state $\omega$ with finite entropies at the strict indices. Constants below depend only on the finite family. For densities $p_j$ of its outputs,
\begin{equation}\label{e:tailsbound}
 S(\omega)+\sum_j\int p_j|\log p_j|
       \le C\left(1+\sum_{j\in A}|h_\omega(Y_j)|\right).
\end{equation}
Use the integer part in each coordinate. For a strict outcome $Y=T+Z'$ in law with a fixed independent nondegenerate Gaussian $Z'$, we have
\[
 H(\lfloor T\rfloor)\le I(T:Y)+C=h(Y)-h(Z')+C .
\]
Indeed the difference of the integer parts of $T$ and $Y$ has uniformly bounded second moment and hence bounded discrete entropy, bounding $H(\lfloor T\rfloor\mid Y)$. The same estimate gives $H(\lfloor Y\rfloor)\le h(Y)+C$. These bounds follow also by first truncating the discrete record.

Take a common measurement $X$ with $B=I$, $N=tI$ for large fixed $t$. Choose $2d$ independent rows from the strict detectors. Each corresponding scalar projection of $X$ has the law of that row outcome plus independent Gaussian noise, by \eqref{e:detectors}. Thus
$H(\lfloor X\rfloor)\le C(1+\sum_{j\in A}|h_\omega(Y_j)|)$.
Here adding a fixed Gaussian costs at most a constant in integer-part entropy. A fixed linear map also costs at most a constant, since the image of any unit cube meets a bounded number of unit cubes. Apply this to the inverse of the matrix of chosen rows, using subadditivity for their joint record.

For any $j$, the law of $Y_j$ convolved with sufficiently large isotropic Gaussian noise is the law of $B_jX$ plus another Gaussian. This follows by making $N_j+uI-tB_jB_j^T$ positive. Removing the added noise costs at most a constant in integer-part entropy by the same difference estimate. Thus all $H(\lfloor Y_j\rfloor)$ satisfy the bound. On each unit cube of mass $p$, normalize the density there. Its positive entropy integral is at most $1/e$ by the pointwise bound, so the contribution before normalization is at most $p\log(1/p)+p/e$. This controls every $\int(-p_j\log p_j)_+$.

For the strict subfamily alone the third case of Theorem~\ref{t:rank} applies. Its positive-slope lower bound controls $S(\omega)$ by the right side of \eqref{e:tailsbound}, even if $S(\omega)$ is initially infinite. Apply the bound to the finite-energy approximants of~\cite[Lemma~8.1]{Nie}, using convergence of the measured entropies and lower semicontinuity of $S$. To bound the negative part of an arbitrary remaining output entropy, add that one measurement with sufficiently small positive weight to the strict subfamily. All fixed-entropy rank differences for nonzero $L$ remain strictly positive, since they take only finitely many values. The zero-slope bound of Theorem~\ref{t:rank} now bounds its entropy from below in terms of the strict ones. This proves \eqref{e:tailsbound}.

Write $A_k=\sqrt{\rho_k}$, $A_0=\sqrt\rho$ and $R_k=A_k-A_0$. Then $r_k=\|R_k\|_2^2\to0$ in the Hilbert--Schmidt norm. Indeed the roots converge in operator norm and hence weakly in Hilbert--Schmidt space by finite-rank approximation, and their Hilbert--Schmidt norms are one. Omit zero differences. At any output let $p_{j,k},p_j,w_{j,k}$ be the densities for $\rho_k,\rho,R_kR_k^*$ respectively. The elementary operator square bounds give
\[
 w_{j,k}\le2(p_{j,k}+p_j),\qquad
 p_{j,k}\le2(p_j+w_{j,k}).
\]
Put $\phi(x)=x(1+|\log x|)$, $\phi(0)=0$. We have $\phi(x)\le C(\phi(y)+\phi(z))$ if $0\le x\le2(y+z)$, by monotonicity and bounded doubling of $\phi$.

At strict outputs the densities are uniformly bounded and converge in $L^1$. Their entropy convergence implies $\phi(p_{j,k})\to\phi(p_j)$ in $L^1$. Indeed the integrals of the parts $p_{j,k}\log_+ p_{j,k}$ converge by Lipschitz continuity on bounded intervals, so the integrals of $\phi$ converge. Pass to an almost everywhere convergent subsequence and use the nonnegative form of Scheff\'e's lemma. This argument applies to every subsequence. The first square bound now gives $\int\phi(w_{j,k})\to0$, since $\int w_{j,k}=r_k\to0$. To justify this step pass in any subsequence to almost everywhere convergence of $w_{j,k}$ to zero and apply dominated convergence with varying majorants converging in $L^1$.

Apply \eqref{e:tailsbound} to $R_kR_k^*/r_k$ and multiply by $r_k$. The terms on the right tend to zero by the preceding estimate and $r_k|\log r_k|\to0$. Undoing the normalization gives $\int\phi(w_{j,k})\to0$ at every output. The second square bound gives convergence of all signed entropy integrals.

The same estimate on the input gives $\sum_l\phi(s_l(R_k)^2)\to0$, with $s_l$ the decreasing singular values starting at one. The rank approximation inequality
$s_{2l-1}(A_k)\le s_l(A_0)+s_l(R_k)$ follows by adding two approximations of rank less than $l$. Thus the entropy tails for $A_k^2$ are uniformly small for large $k$, by \eqref{e:tailsbound} at $\rho$ and the same doubling bound. Convergence of each eigenvalue gives $S(\rho_k)\to S(\rho)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:stability}]
Take the Gaussian competitors from the proof of Theorem~\ref{t:rank}. Zero-slope coercivity, continuity of $m$ and uniqueness give convergence of their covariances to $V_s$. The sum of the nonnegative output entropy differences tends to zero with the given weights, so each measured entropy converges to the corresponding Gaussian value.

Use the change \eqref{e:change} at $V_s$. By the supporting plane for the changed data, each strict deficit in \eqref{e:strictnoise} tends to zero. After whitening, the variables on the right have the fixed Gaussian component required by Lemma~\ref{l:nosplit}. Thus each strict output is tight up to translation.

Choose independent rows as in Lemma~\ref{l:entropycontinuity}. A single input displacement centers these $2d$ scalar outcomes at the chosen translation centers. The measurement $X$ with $B=I$, $N=tI$ is then tight because each of these scalar projections is tight. This makes the displaced states precompact in trace norm. Indeed for $t=1/2$ the measurement has operator density $(2\pi)^{-d}D(x)|0\rangle\langle0|D(x)^*$, as one verifies by Fourier transformation of the vacuum kernel. Larger $t$ adds classical Gaussian noise. In either case a bounded set has trace-class effect, of trace its volume divided by $(2\pi)^d$. If this effect has expectation at least $1-\epsilon$, its spectral projection above $1/2$ is finite rank and has expectation at least $1-2\epsilon$. Finite-dimensional compression as in Lemma~\ref{l:compact} proves precompactness.

At any trace-norm limit the strict measurements, including the changed ones, converge in total variation. Lemma~\ref{l:nosplit} shows that their limiting laws are Gaussian translates with the reference covariances. In particular their original entropies converge to those of the limit. Lemma~\ref{l:entropycontinuity} now passes the entire cost and input entropy to the limit, which must be a displacement of $\sigma_{V_s}$ by Theorem~\ref{t:rank}. This proves \eqref{e:stability}. For a subcritical tilted cost choose an intermediate slope between $\lambda$ and $\lambda_c$ to bound the input entropies. Strict convexity and continuity of $m$ then force convergence to the unique minimizing entropy, giving the last assertion.
\end{proof}

\section{Measurement frames, trace bounds and contraction}\label{s:applications}

\subsection{A common noise level}

Suppose the rows of each $B_j$ are orthonormal and
\begin{equation}\label{e:tight}
    P_j=B_j^TB_j,\qquad \sum_j c_jP_j=I_{2d},
    \qquad N_j=tI_{m_j},\quad t\ge0 .
\end{equation}
We require \eqref{e:detectors}. In particular, at zero noise the rows of each measurement are commuting quadratures. They may fail to commute across measurements.

\begin{corollary}\label{c:tight}
At $s=d g(n)$ and $v=n+1/2$, under \eqref{e:tight} the sharp bound is
\[
             F(\rho)\ge d\log\big(2\pi e(v+t)\big).
\]
For $t>0$ the only minimizing Gaussian covariance is $v I$. Under \eqref{e:cover} all minimizers are displacements of this thermal product. At $t=0$ the minimizing Gaussian covariances are exactly $v M$, where $M$ is symmetric positive definite, symplectic and commutes with every $P_j$.
\end{corollary}

\begin{proof}
At $vI$ one has $G=(v+t)^{-1}I$, so Proposition~\ref{p:balance} applies, and $\sum c_jm_j=2d$. Theorem~\ref{t:cover} gives the all-state assertion. To classify Gaussian solutions use
\[
 \sum_j c_j\log\det(B_jVB_j^T+tI)
       \ge\tr\log(V+tI)
       \ge 2d\log\big((\det V)^{1/(2d)}+t\big).
\]
For the first inequality diagonalize each compression and apply scalar concavity of the logarithm to the spectral measure of $V+tI$ in each lifted eigenvector. Equality requires and suffices that each row space reduce $V$. The second inequality is Jensen's inequality for $x\mapsto\log(e^x+t)$ on the logarithms of the ordinary eigenvalues, strict for $t>0$ unless they coincide. Finally $\log\det V=2\sum_l\log\nu_l\ge2d\log v$ by strict convexity of $\log(g^{-1}(x)+1/2)$ from Section~\ref{s:means}. Equality means all $\nu_l=v$, equivalently $V/v$ is positive symplectic.
\end{proof}

For $B=I$ and $t=1/2$ the minimum is the known multimode Wehrl entropy bound of De Palma, Trevisan and Giovannetti~\cite{DP}, after converting the reference measure. This single detector lies on the boundary $C\succeq0$ with a kernel. The all-state conclusion under \eqref{e:cover} applies to a single such detector with any additional positive isotropic noise.

For the two detectors of \eqref{e:noisy} a reciprocal dilation makes the two variances equal to $\sigma_Q\sigma_P$ without changing the entropy sum. Thus for positive noises the only minimizers are translates of the Gaussian state with blocks $v(\sigma_Q/\sigma_P)I$ and $v(\sigma_P/\sigma_Q)I$ in position and momentum order, with zero cross covariance. Here the integrability condition is on the noisy outputs alone.

\subsection{The optimal trace inequality}

Suppose the third case of Theorem~\ref{t:rank} holds. For $0<\lambda<\lambda_c$ let $s_\lambda$ be the root of $m'(s)=\lambda$, write $V=V_{s_\lambda}$ and put $C(\lambda)=m(s_\lambda)-\lambda s_\lambda$. For each output let $U_j$ be a real measurable potential bounded below with
$0<A_j=\int e^{-U_j(y)}\dd y<\infty$.
Use the operator $K$ defined by the sum of the measurement forms with expectations
\[
     \Tr(\rho K)=\sum_j c_j\int U_j(y)p_j(y)\dd y.
\]
We assume the common form domain dense. After adding constants the forms are increasing limits of bounded nonnegative forms by truncation and their finite sum is closed.

\begin{theorem}\label{t:tracegeneral}
The sharp trace bound is
\begin{equation}\label{e:tracegeneral}
     \lambda\log\Tr e^{-K/\lambda}
            \le \sum_j c_j\log A_j-C(\lambda).
\end{equation}
Equality holds exactly when for a common $u\in\R^{2d}$ the normalized densities $A_j^{-1}e^{-U_j}$ are Gaussian with means $B_j u$ and covariances $W_j(V)$.
\end{theorem}

\begin{proof}
For finite form expectation the entropy condition follows from
\[
    (-p_j\log p_j)_+\le p_j(U_j)_++e^{-U_j}/e .
\]
For such states with finite $S(\rho)$, the compactness argument at the start of the proof of Theorem~\ref{t:rank} gives finite output entropies. With $q_j=A_j^{-1}e^{-U_j}$,
\[
 \lambda S(\rho)-\Tr(\rho K)
  =\sum_j c_j\log A_j
     -(F(\rho)-\lambda S(\rho))-\sum_j c_j\calD(p_j\|q_j).
\]
This bounds the left side by the right side of \eqref{e:tracegeneral}. In particular every spectral subspace of $K$ below a finite level has finite dimension, by taking uniform mixtures on its finite-dimensional subspaces. Testing normalized Gibbs weights on these spectral subspaces and passing to the limit proves the bound. The same estimate with a slightly larger $\lambda<\lambda_c$ ensures that the Gibbs state for the original $\lambda$ has finite form expectation and entropy. Equality requires this state to minimize $F-\lambda S$ and to realize all the $q_j$ simultaneously. Theorem~\ref{t:rank} gives the stated form. Conversely the displaced Gaussian realizes the bound in the variational formula for these densities.
\end{proof}

The trace constant also remains sharp at $\lambda=\lambda_c$ with $C(\lambda_c)=\inf_s(m(s)-\lambda_c s)$. The same finite-dimensional test gives the inequality. For sharpness take $q_j$ to be the Gaussian outputs of $\sigma_{V_s}$ and $U_j=-\log q_j$. These quadratic forms have a common dense domain. The variational lower bounds then converge to $-C(\lambda_c)$ as $s\to\infty$.

\subsection{Extremizers of relative entropy contraction}

Fix a faithful centered reference $\sigma_V$ in \eqref{e:detectors}, with at least one nonzero gain. Write $\beta=\beta(V)$ and
\[
 b_*=\|\beta^{-1/2}G(V)\beta^{-1/2}\|_{\op},
 \qquad L_*=\ker(b_*\beta-G(V)).
\]
The constant $b_*$ is the least one in \eqref{e:comparison} for all outputs by~\cite[Theorem~3.1]{Nie}. It is attained by displacements in $L_*$. We give an equality criterion requiring the strict measurements to see only this subspace.

\begin{proposition}\label{p:extreme}
If $L_*\cap\ker G_A(V)=\{0\}$, then the equality states of finite input divergence at $b_*$ are precisely the displacements of $\sigma_V$ by vectors in $L_*$.
\end{proposition}

\begin{proof}
Finite input divergence implies finite energy by the truncated Gibbs test in Section~\ref{s:dual} in Williamson coordinates. Centering the input with mean $u$ removes exactly $u^T(b_*\beta-G(V))u/2$ from the deficit. Thus $u\in L_*$ at equality and the centered state also gives equality.

For a strict index \eqref{e:strictnoise} is equivalent to
\[
 \calD(p_j\|\gamma_{W_j(V)})
       \le a\calD(p_j^-\|\gamma_{a W_j(V)}),
\]
where $p_j^-$ is the density of $Y_j^-$. Indeed the excess second moment from the reference is the same before and after addition of the independent noise. The changed family has the same $G(V)$, so equality requires every strict output of the centered input to coincide with its reference. The hypothesis is equivalent to $b_*\beta-G_{A^c}(V)\succ0$ by adding two positive semidefinite matrices. Use \eqref{e:comparison} on the remaining indices with a strictly smaller coefficient. The centered input divergence must vanish.
\end{proof}

\begin{corollary}\label{c:allcoinequality}
In Theorem~\ref{t:sdpi} put
\[
             a_Q=\frac{rv}{v+\sigma_Q^2},\qquad
             a_P=\frac{(1-r)v}{v+\sigma_P^2}.
\]
If they differ, the maximizers in \eqref{e:factor} are exactly the nonzero displacements of $\omega$ in the block with the larger coefficient. If they agree and some noise is positive, all nonzero displacements of $\omega$ are the maximizers. In the remaining case the maximizers are all equality states of Theorem~\ref{t:sharp} at that occupation, except $\omega$.
\end{corollary}

\begin{proof}
Equality in the chain of Section~\ref{s:dual} requires equality in \eqref{e:sdpi}, hence a displaced thermal product with position and momentum covariances $vM$ and $vM^{-1}$. When the two coefficients differ, the smaller one multiplies a divergence that must vanish before the noise is added. This forces $M=I$ and zero mean on that block. In a tie with positive noise on a block, equality in the Gaussian smoothing step requires the original covariance in that block to be $vI$. Indeed the scalar inequality $\log(1-u+ux)\ge u\log x$ for each eigenvalue ratio $x$ is strict unless $x=1$, since $0<u<1$ there. Again $M=I$. In a noiseless tie the quotient uses \eqref{e:sdpi} directly. All listed states give equality.
\end{proof}

\section*{Verification}

The Lean supplement verifies parts of Sections~\ref{s:main}--\ref{s:tail}, \ref{s:dual} and~\ref{s:pair}. It proves the scalar supporting inequalities, the Gaussian characterization from vanishing conditional means, and the crossed calculation. The declaration \texttt{Thermal.Model.density\_bound} deduces the entropy bound and finiteness from explicit state-space, splitting, approximation and envelope hypotheses. The shared-choice and detector results also have explicit interfaces. The quantum realization of these hypotheses, the classification of states, the trace inequalities and all the results of Sections~\ref{s:balance}--\ref{s:applications} are outside the formalization. The supplement gives the precise hypotheses and the recorded checks.

\Needspace{14\baselineskip}
\section*{Acknowledgment}

I asked for a search across subjects for problems admitting a sharp result over the full range of parameters. In particular, I encouraged carrying ideas from one problem to another and pursuing uniform statements beyond individual cases.
Astra, an AI assistant from OpenAI, identified the question about prescribed entropy while studying the Fourier transform at finite matrix levels, developed the conditional identity, the rotation and equality arguments and the applications, and drafted and checked the manuscript. A separate pass with Astra supplied the large-noise argument for posterior covariances. I asked for the precise scope of the formal verification to be recorded. For this revision Astra developed the stationarity, attainment, asymptotic and stability arguments, prepared the Lean supplement for the earlier results and checked its correspondence with the text.

\end{document}